\documentclass[12pt,a4paper,leqno]{amsart}
\usepackage[left=25mm,right=25mm,top=35mm,bottom=38mm]{geometry}
\usepackage[OT1]{fontenc}

\usepackage{amssymb,mathtools}
\usepackage{enumitem}
\usepackage[bookmarksnumbered=true,pdfauthor={Runhong Zong},
  pdftitle={Equality in the Demailly-Pham Inequality and Monomial Valuations}]{hyperref}
\usepackage{bookmark}

\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathbb A}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fq}{\mathfrak q}
\newcommand{\dd}{\mathrm d}
\newcommand{\len}{\ell}
\newcommand{\cl}[1]{\overline{#1}}
\DeclareMathOperator{\lct}{lct}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\htp}{ht}
\DeclareMathOperator{\ini}{in}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks[1]

\makeatletter
\def\ps@references{%
  \let\@oddfoot\@empty\let\@evenfoot\@empty
  \def\@evenhead{\normalfont\scriptsize\thepage\hfil}%
  \def\@oddhead{\normalfont\scriptsize\hfil\thepage}}
\makeatother

\title[Equality in the Demailly--Pham inequality]
{Equality in the Demailly--Pham inequality\\ and monomial valuations}

\author[Yuhan Liang]{Yuhan Liang}
\address{Yuhan Liang, School of Mathematics, Nanjing University, Nanjing, Jiangsu, China, 210093}
\email{yuhanliang@smail.nju.edu.cn
}
\author[Runhong Zong]{Runhong Zong}
\address{Runhong Zong, School of Mathematics, Nanjing University,
204 Xinren Building, No.\,22 Hankou Road, Nanjing, Jiangsu, China, 210093}
\email{rzong@nju.edu.cn}

\date{December 12, 2026}

\begin{document}
\begin{abstract}
We prove Bivi\`a-Ausina's 2024 conjecture on equality in the
Demailly--Pham inequality. An ideal of finite positive colength in
$\C\{X_1,\ldots,X_n\}$ attains equality precisely when its integral
closure coincides with that of an ideal generated by pure powers of
local coordinates. These coordinates may be chosen to be polynomials.

We prove Baily's conjectures for ideals of arbitrary codimension in
$\C[[X_1,\ldots,X_n]]$ and for real valuations of finite log
discrepancy. In the valuation case, equality forces the center to be
regular and the valuation to be monomial in parameters of the original
ring. Our proof uses a volume inequality along a coordinate flag
whose equality case yields triangular polynomial coordinates.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

Let $R=\C[[X_1,\ldots,X_n]]$ with maximal ideal $\fm$. If
$I=(X_1^{b_1},\ldots,X_l^{b_l})$, where $b_1\le\cdots\le b_l$ are
positive integers, then
\[
 \lct(I)=\frac1{b_1}+\cdots+\frac1{b_l}.
\]
The exponents can be read off from general linear sections. The
multiplicity of the image of $I$ on a general $j$-dimensional section
is $b_1\cdots b_j$ for $1\le j\le l$. Thus the threshold of $I$ is
determined by these $l$ multiplicities. We ask when the same formula
computes the threshold of an arbitrary ideal.

For a nonzero proper ideal $I$ of height at least $l$, write
$\sigma_j(I)$ for the multiplicity on a general $j$-dimensional
section through the origin, and put $\sigma_0(I)=1$. Equivalently,
$\sigma_j(I)$ is the Rees mixed multiplicity of $j$ copies of $I$
and $n-j$ copies of $\fm$. Set
\begin{equation}\label{eq:DP}
 E_l(I)=\sum_{j=1}^l\frac{\sigma_{j-1}(I)}{\sigma_j(I)}.
\end{equation}
For ideals of finite positive colength, Demailly and Pham \cite{DP}
proved $E_n(I)\le\lct(I)$ as part of a more general result on
plurisubharmonic singularities. The inequality
\begin{equation}\label{eq:lower}
                         E_l(I)\le\lct(I)
\end{equation}
in arbitrary codimension was studied by Rashkovskii
\cite[Theorem~1.4]{Rash} and proved in the present algebraic setting
by Baily \cite[Theorem~3.9]{Baily}.

Even in two variables the choice of coordinates matters. Consider
\[
                    I=((y-x^2)^2,x^5)\subset\C[[x,y]].
\]
We have $\sigma_1(I)=2$, $\sigma_2(I)=10$, and
$\lct(I)=1/2+1/5=E_2(I)$. Yet the integral closure of $I$ contains
the square of no nonzero linear form in $x,y$. Indeed, on the curve
$y=x^2$ such a square has order at most four, whereas the image of
$I$ has order five. The change of coordinates $y\mapsto y-x^2$
accounts for equality.

\subsection{The two equality problems}
In 2024, Bivi\`a-Ausina conjectured that a change of coordinates
accounts for every case of equality for ideals of finite positive
colength \cite[Remark~3.7(a)]{BA25}. More precisely, let $I$ be such
an ideal in the local ring $\C\{X_1,\ldots,X_n\}$ of holomorphic
germs at the origin. Write $\cl J$ for the integral closure of an
ideal $J$. The conjecture asserts that $\lct(I)=E_n(I)$ if and only
if $I$ becomes \emph{diagonal} after a local biholomorphism, in the
sense that $\cl I=\cl{(y_1^{b_1},\ldots,y_n^{b_n})}$ for some local
holomorphic coordinates $y_i$ and positive integers $b_i$.

Rashkovskii \cite[Theorem~1.5]{Rash} treated the case of
multi-circled singularities. In fixed coordinates Bivi\`a-Ausina
\cite[Theorem~13]{BA17} characterized diagonal ideals under a
condition on the threshold of the associated monomial ideal.
Baily \cite[Theorem~5.1]{Baily} proved the homogeneous case.
Our first theorem proves his conjecture for formal power series
in arbitrary codimension \cite[Conjecture~6.2]{Baily}.

\goodbreak
\begin{samepage}
\begin{theorem}\label{thm:ideals}
Let $0\ne I\subsetneq R$ and $1\le l\le\htp I$. Then
$\lct(I)=E_l(I)$ if and only if there are regular parameters
$y_1,\ldots,y_n$ of $R$ and positive integers $b_1\le\cdots\le b_l$
such that
\begin{equation}\label{eq:diagonal}
              \cl I=\cl{(y_1^{b_1},\ldots,y_l^{b_l})}.
\end{equation}
In this case $\htp I=l$ and $b_j=\sigma_j(I)/\sigma_{j-1}(I)$.
\end{theorem}
\end{samepage}

For $l=n$, Theorem~\ref{thm:ideals} yields Bivi\`a-Ausina's
conjecture in the analytic ring (Corollary~\ref{cor:analytic}).
Indeed, finite colength allows us to truncate the formal parameters
$y_i$ to polynomials without changing the ideal generated by their
powers. These polynomials define a local biholomorphism at the origin.

The second problem concerns a real valuation $v$ of $\Frac R$
nonnegative on $R$, with center $\fp=\{f\in R\mid v(f)>0\}$ of
height $h\ge1$. Write $A_R(v)$ for its log discrepancy in the sense
of Jonsson and Musta\c{t}\u{a} \cite{JM}. For $1\le j\le h$ set
\begin{equation}\label{eq:S}
 \fa_m(v)=\{f\in R\mid v(f)\ge m\},\qquad
 S_j(v)=\lim_{m\to\infty}\frac{\sigma_j(\fa_m(v))}{m^j}.
\end{equation}
Put $S_0(v)=1$. When $A_R(v)<\infty$, the limits exist and are
strictly positive. We write
\[
 E_l(v)=\sum_{j=1}^l\frac{S_{j-1}(v)}{S_j(v)}
 \qquad (1\le l\le h).
\]
A valuation is monomial in parameters $y_1,\ldots,y_n$ with
nonnegative weights $a_i$ if
\begin{equation}\label{eq:monomial}
 v\Big(\sum_\alpha c_\alpha y^\alpha\Big)
       =\min_{c_\alpha\ne0}\sum_i a_i\alpha_i
       \qquad(c_\alpha\in\C).
\end{equation}
When some weights vanish, we may group the corresponding variables
into the coefficient ring.

\begin{theorem}\label{thm:valuations}
Suppose $A_R(v)<\infty$ and $1\le l\le h$. Then $E_l(v)\le A_R(v)$.
Equality holds if and only if $h=l$ and $v$ is monomial in a regular
system of parameters of $R$ with precisely $h$ positive weights.
In this case $R/\fp$ is regular and the positive weights, in
nondecreasing order, are
\[
             a_i=\frac{S_{h-i}(v)}{S_{h-i+1}(v)}
                  \qquad(1\le i\le h).
\]
\end{theorem}

This proves the finite equality case of
\cite[Conjecture~6.3]{Baily}. We discuss the finiteness assumption
in Remark~\ref{rem:infinite}. Baily proved the cases $l=1$ and $n=2$
in \cite[Propositions~6.8 and 6.9]{Baily}. In dimension two the
result is closely related to the comparison of thinness and skewness
in the valuative tree \cite[Proposition~3.48]{FJ}.

\subsection{Rigidity along a coordinate flag}
Our third theorem concerns restrictions to successive coordinate
subfields. In characteristic zero we extend the leading coefficient
estimate for divisorial valuations in \cite[Lemma~3.1]{Zong} to
real valuations of finite log discrepancy. This gives a volume
bound at each step of an arbitrary flag. In the equality case we
can choose monomial coordinates preserving the flag.

Let $K$ be a field of characteristic zero and let $v$ be a real
valuation of $K(x_1,\ldots,x_n)$ centered at the origin of
$\A^n_K$, with finite log discrepancy. For $1\le i\le n$, restrict
$v$ to $K(x_1,\ldots,x_i)$ without rescaling and denote the
restriction by $v_i$. Write $A_i$ and $V_i$ for its log discrepancy
and volume at the origin of $\A^i_K$. Set $A_0=0$, $V_0=1$ and
$d_i=A_i-A_{i-1}$.

\goodbreak
\begin{samepage}
\begin{theorem}\label{thm:flag}
For any such coordinate flag one has
\begin{equation}\label{eq:introflag}
 \frac{V_{i-1}}{V_i}\le d_i\quad (1\le i\le n),
 \qquad\text{and hence}\qquad V_n\prod_{i=1}^n d_i\ge1.
\end{equation}
For the given flag, $V_n\prod_{i=1}^n d_i=1$ if and only if $v$
is monomial with weights $d_1,\ldots,d_n$ in triangular polynomial
coordinates
\[
 y_i=x_i-P_i(y_1,\ldots,y_{i-1}),\qquad P_i\in K[Y_1,\ldots,Y_{i-1}],
\]
where $P_1=0$ and each monomial $Y^\alpha$ of $P_i$ satisfies
$0<\sum_{j<i}\alpha_jd_j<d_i$.
\end{theorem}
\end{samepage}

\subsection{Outline of the proof}
Suppose first that $v$ in Theorem~\ref{thm:valuations} is centered
at the closed point. Choose $x_1,\ldots,x_n$ giving a simultaneous
general flag for the valuation ideals, as in
Section~\ref{subsec:families}. Restriction to
$\C(x_1,\ldots,x_n)$ preserves discrepancy and volume. Comparing
the volumes in Theorem~\ref{thm:flag} with the mixed multiplicities
of the valuation ideals gives
\begin{equation}\label{eq:introslice}
                       V_n\le V_i S_{n-i}(v).
\end{equation}
Here $V_i$ is computed by restricting the valuation to the first
$i$ variables, while $S_{n-i}$ is computed on the complementary
section cut out by those variables.

By \eqref{eq:introslice}, the successive volume ratios satisfy
product inequalities which imply
\[
 E_n(v)\le\sum_{i=1}^n\frac{V_{i-1}}{V_i}
          \le\sum_{i=1}^n(A_i-A_{i-1})=A_R(v).
\]
A related passage from products to sums, using increments of
sectional log canonical thresholds, occurs in
\cite[Theorem~1.2 and Remark~1]{Hiep}. If $E_n(v)=A_R(v)$, then
$V_{i-1}/V_i=d_i$ for every $i$, so Theorem~\ref{thm:flag} gives
monomial coordinates.

The proof of Theorem~\ref{thm:flag} occupies Section~\ref{sec:flag}.
Differentiation in the last variable gives the bound on each
volume ratio. Once the restriction to the first $i-1$ variables
is monomial, a relation among the first $i$ initial forms either
allows us to increase the value of the last variable by a triangular
change of coordinates or forces $V_i>V_{i-1}/d_i$. The distinction
depends on the weight of the irreducible generator of the ideal of
relations. In the latter case we count independent classes using
powers of this generator.

When equality holds and the center has positive dimension,
localization gives monomial coordinates over the function field of
the center. To rule out poles in their coefficients, we apply
Lemma~\ref{lem:finite}, the finite multiplicity estimate underlying
\eqref{eq:introslice}, to specializations of the valuation ideals.
This allows us to estimate the specialized ideals without
assuming that they are the ideals of a valuation.

Finally, following the reduction of \cite[Proposition~6.7]{Baily},
we apply Theorem~\ref{thm:valuations} to a divisor computing
$\lct(I)$. A multiplicity calculation shows that the reciprocals
of its normalized positive weights are integers.

\section{Mixed multiplicities and log discrepancies}\label{sec:prelim}

\subsection{Sections and graded families}\label{subsec:families}
For the moment let $R=K[[X_1,\ldots,X_n]]$ over an uncountable
field $K$ of characteristic zero. We will also use completions of
localizations of this ring. Write $e_R(J)$ for the Hilbert--Samuel
multiplicity of an $\fm$-primary ideal $J$, and $e(R)$ for the
multiplicity of the maximal ideal. We use $\N=\{0,1,\ldots\}$.

Let $I$ have height at least $j$. For general $f_1,\ldots,f_j\in I$
and general $u_1,\ldots,u_{n-j}\in\fm$, one has
\begin{equation}\label{eq:sections}
 \sigma_j(I)=\len_R R/(f_1,\ldots,f_j,u_1,\ldots,u_{n-j})
       =e_{R/(u)}(I R/(u)).
\end{equation}
Here general elements may be chosen as linear combinations of any
fixed generators. We use the general intersection formula and
log-convexity of Rees mixed multiplicities in the form of
\cite[Proposition~2.37]{Baily}. In particular
\begin{equation}\label{eq:convex}
 \sigma_j(I)^2\le \sigma_{j-1}(I)\sigma_{j+1}(I)
                  \qquad (1\le j<\htp I).
\end{equation}

We recall why any tuple of the indicated type having finite colength
gives an upper bound in \eqref{eq:sections}. Suppose a given tuple
has colength $b$. Work modulo $\fm^{b+1}$ and vary the tuple along a
line from it to a general tuple. The rank of the matrix of generators
and their multiples in this finite-dimensional space is at least its
initial rank on a nonempty open set of the line. We may also require
the new tuple to satisfy the generality conditions on its images in
$I/\fm I$ and $\fm/\fm^2$. If $Q$ denotes the new ideal, then
$\len R/(Q+\fm^{b+1})\le b$. Hence
$\fm^b\subseteq Q+\fm^{b+1}$ and Nakayama's lemma gives $\fm^b\subseteq Q$.
This proves the assertion. The same argument applies after completing
a regular local ring containing a field.

It follows that $I\subseteq J$ implies $\sigma_j(I)\ge\sigma_j(J)$
in the range in which both are defined. Formula~\eqref{eq:sections}
also gives $\sigma_j(I^m)=m^j\sigma_j(I)$ and invariance under integral
closure. Indeed, a reduction equation persists on a general section.

Let $I_\bullet=(I_m)_{m\ge1}$ be a family of proper ideals with
$I_m I_b\subseteq I_{m+b}$ and $\htp I_m\ge h$ for all $m$.
For $j\le h$ the limits
\[
                    S_j(I_\bullet)=
               \lim_{m\to\infty}\frac{\sigma_j(I_m)}{m^j}
\]
exist. For each $m,j$, the ordered bases of $\fm/\fm^2$ whose first
$n-j$ linear forms compute \eqref{eq:sections} contain a dense open
subset of the space of ordered bases. The intersection of these
countably many open subsets has a $K$-point since $K$ is uncountable.
We call a flag obtained from such a point a \emph{simultaneous
general flag} for $I_\bullet$. For a fixed $j$, let $T$ denote the
regular local ring of the corresponding $j$-dimensional section.
The images $J_m=I_mT$ form a graded family of ideals of finite colength. The
volume--multiplicity theorem \cite[Theorem~6.5]{Cut} gives
\begin{equation}\label{eq:cut}
 S_j(I_\bullet)=\lim_m\frac{e_T(J_m)}{m^j}
              =\lim_m\frac{j!\,\len_T(T/J_m)}{m^j}.
\end{equation}
The limits are finite since $I_1^m\subseteq I_m$. Log-convexity
passes to the limit. For a valuation centered at the closed point
we write $V=\vol_R(v)=S_n(v)$. Whenever the $S_j(v)$ are positive
for $j\le l$, the definition gives $E_l(v)=\lim_m mE_l(\fa_m(v))$.

For a positive sequence $T=(1,T_1,\ldots,T_h)$ we use the notation
$E_l(T)=\sum_{j=1}^l T_{j-1}/T_j$. The following strict comparison
will be used twice. We include the short argument, cf.\
\cite[Proposition~10]{BA17}.

\begin{lemma}\label{lem:strict}
Suppose $U,T$ are positive log-convex sequences with $U_0=T_0=1$
and $U_j\ge T_j$ for $1\le j\le l$. Then $E_l(U)\le E_l(T)$, with
equality only if $U_j=T_j$ for $1\le j\le l$.
\end{lemma}
\begin{proof}
The segment $S(t)=(1-t)T+tU$, $0\le t\le1$, is log-convex in its
indices by Cauchy--Schwarz. Along this segment
\[
 \frac{\partial E_l}{\partial S_j}
  =\frac1{S_{j+1}}-\frac{S_{j-1}}{S_j^2}\le0 \quad (j<l),
 \qquad
 \frac{\partial E_l}{\partial S_l}=-\frac{S_{l-1}}{S_l^2}<0.
\]
If $j$ is the largest index at most $l$ with $U_j>T_j$, equality
would require $j<l$ and $S_j(t)^2=S_{j-1}(t)S_{j+1}(t)$ throughout.
The left hand side is quadratic in $t$, whereas the right hand side
is affine since $S_{j+1}$ is constant.
\end{proof}

\subsection{Valuations and changes of rings}
We use log discrepancies on regular excellent schemes in
characteristic zero as in \cite[Section~5]{JM}. For a prime divisor
$E$ on a regular model $\pi:Y\to X$ and $c>0$,
\[
              A_X(c\ord_E)=c(1+\ord_E K_{Y/X}).
\]
On a simple normal crossings model the discrepancy of a monomial
valuation is the sum of its weights times the discrepancies of the
corresponding divisors. The discrepancy of an arbitrary valuation is
the supremum of the discrepancies of its retractions to such models.

Suppose $v$ is centered at $\fp$ and $A_R(v)<\infty$. Write
$\ord_{\fp}$ for ordinary order on $R_{\fp}$. By
\cite[Proposition~5.10]{JM},
\begin{equation}\label{eq:izumi}
 v(\fp)\ord_{\fp}(f)\le v(f)\le A_R(v)\ord_{\fp}(f)
                    \qquad(f\in R_{\fp}\setminus\{0\}).
\end{equation}
In particular, when $\fp=\fm$, the limits $S_j(v)$ are positive.
Indeed $\fa_m(v)\subseteq\fm^{\lceil m/A_R(v)\rceil}$. For other
centers positivity will follow from Lemma~\ref{lem:localize}.

Let $R_\eta=\widehat{R_{\fp}}$. By
\cite[Corollary~5.11 and Proposition~5.13(i)]{JM}, $v$ extends
uniquely to a valuation $v_\eta$ on $\Frac R_\eta$ centered at its
closed point and
\begin{equation}\label{eq:completion}
 A_{R_\eta}(v_\eta)=A_R(v),\qquad
 \fa_m(v_\eta)=\fa_m(v)R_\eta .
\end{equation}
For the second equality, elements outside $\fp$ have value zero,
and the lower bound in \eqref{eq:izumi} puts a sufficiently high
power of $\fp R_\eta$ in each fixed valuation ideal. Membership can
therefore be checked on finite approximations from $R_{\fp}$.

In particular, if $v$ is centered at the closed point and
$x_1,\ldots,x_n$ are regular parameters over $K$, its restriction
to $K(x_1,\ldots,x_n)$ has the same discrepancy and volume as $v$.
For discrepancy this follows by applying \cite[Proposition~5.13(i)]{JM}
to the completion of $K[x_1,\ldots,x_n]_{(x)}$. For volume, a
polynomial truncation of sufficiently high degree represents any
class modulo a fixed valuation ideal. Both observations apply over
any coefficient field of the complete regular local ring.

\section{Volumes along a coordinate flag}\label{sec:flag}

Let $K$ be a field of characteristic zero and $v$ a real valuation
centered at the origin of $\A^n_K$, of finite log discrepancy. For
$1\le i\le n$ put
\[
 K_i=K(x_1,\ldots,x_i),\quad R_i=K[x_1,\ldots,x_i]_{(x_1,\ldots,x_i)},
 \quad v_i=v|_{K_i}.
\]
We set $K_0=K$, and retain the scale of every restriction. Write
\[
 A_i=A_{\A^i_K}(v_i),\quad d_i=A_i-A_{i-1},\quad
 V_i=\vol_{R_i}(v_i),\qquad A_0=0,\quad V_0=1.
\]
The $A_i$ are finite by the discrepancy comparison for the smooth
coordinate projections \cite[Proposition~5.13]{JM}. No generality
assumption on the flag is needed in this section. The volume limits
exist by the regular local case of \cite[Theorem~6.5]{Cut}, which
also applies when $K$ is countable.

\subsection{Differentiation in the last variable}
\begin{lemma}\label{lem:derivative}
For $g\in K_i$ with $\partial_{x_i}g\ne0$ one has
\begin{equation}\label{eq:derivative}
                 v_i(\partial_{x_i}g)\ge v_i(g)-d_i .
\end{equation}
In particular $d_i\ge v(x_i)>0$. If $g=\sum_{j=0}^D b_j x_i^j$
with $b_j\in K_{i-1}$ and $b_D\ne0$, then
\begin{equation}\label{eq:polynomial}
                    v_i(g)\le v(b_D)+Dd_i .
\end{equation}
\end{lemma}

\begin{proof}
For $i=1$ the valuation is a positive multiple of order at the
origin and the assertion is immediate. For $i>1$ first suppose that
$v_i$ is a positive multiple of a divisorial valuation. Then so is
$v_{i-1}$. Indeed, it is nontrivial and discrete up to scale. The
increase of residue transcendence degree in $K_i/K_{i-1}$ is at most
one, so its residue field has transcendence degree at least $i-2$
over $K$. The reverse inequality follows from Abhyankar's inequality.
This is the divisorial case of equality in that inequality.

On a model smooth along the generic point of the divisor of $v_i$
take the lattice of
differentials with logarithmic poles along the divisor. For a local
equation $t$ and lifts $u_2,\ldots,u_i$ of a separating transcendence
basis of its residue field over $K$, the lattice has basis
\[
              \dd t/t,\ \dd u_2,\ldots,\dd u_i.
\]
We measure the order of a form by the minimum of the $v_i$-values
of its coefficients in the induced exterior basis. The order of
$\dd x_1\wedge\cdots\wedge\dd x_i$ is $A_i$, since replacing
$\dd t$ by $\dd t/t$ adds $v_i(t)$ to the relative canonical order.

Set $\omega=\dd x_1\wedge\cdots\wedge\dd x_{i-1}$. On the preceding
DVR its logarithmic order is $A_{i-1}$. Pullback takes the preceding
logarithmic lattice into the present one. In fact, a uniformizer
of the preceding DVR has the form $t^e u$ with $u$ a unit, and
$\dd\log(t^e u)=e\,\dd t/t+\dd u/u$. Regular differentials pull
back to regular differentials. Thus the order of $\omega$ upstairs
is at least $A_{i-1}$. Also $\dd g=g\,\dd\log g$ has logarithmic
order at least $v_i(g)$, even if $g$ has a pole. The identity
\[
 \omega\wedge\dd g=(\partial_{x_i}g)
                         \dd x_1\wedge\cdots\wedge\dd x_i
\]
gives $A_i+v_i(\partial_{x_i}g)\ge A_{i-1}+v_i(g)$.

We explain the approximation in the general case. For each
$\epsilon>0$, lower semicontinuity of discrepancy
\cite[Lemma~5.7]{JM} and continuity of restriction give a
neighborhood of $v_i$ on which
\[
             A_{\A^{i-1}_K}(w|_{K_{i-1}})>A_{i-1}-\epsilon .
\]
Shrink it so that the values of $g,\partial_{x_i}g$ differ from
their values at $v_i$ by less than $\epsilon$. There is a positive
multiple $w$ of a divisorial valuation in this neighborhood, centered
at the origin, with $A_{\A^i_K}(w)\le A_i+\epsilon$. Indeed, take a
basic neighborhood specified by finitely many rational functions.
Resolve their zeros and poles together with the maximal ideal.
Retraction to the resulting normal crossings model preserves all the
specified values and does not increase discrepancy. Approximate the
positive weights on its stratum by positive rational weights.
The maximal ideal still has positive value, and discrepancy varies
linearly on this cone. Rational weights give a divisorial valuation
up to scale. This argument uses only finitely many tests at a time.
Applying the divisorial inequality to $w$ and letting $\epsilon$
tend to zero proves \eqref{eq:derivative}.

Take $g=x_i$ and then apply \eqref{eq:derivative} successively to
a polynomial of degree $D$. Its $D$-th derivative is $D!b_D$, and
the ground field has characteristic zero.
\end{proof}

\begin{proposition}\label{prop:basicvol}
For each $i$ one has $V_i\ge V_{i-1}/d_i$.
\end{proposition}
\begin{proof}
For $i=1$ we have $V_1=1/v(x_1)=1/d_1$. For $i>1$ and each $j\ge0$
with $jd_i<m$, choose polynomial representatives of a $K$-basis of
\[
              R_{i-1}/\fa_{m-jd_i}(v_{i-1}).
\]
Here and below $\fa_t$ is defined by the same inequality as
$\fa_m$ for every real $t>0$. Multiply the chosen representatives
by $x_i^j$. In a nonzero linear combination of the resulting
polynomials, the coefficient $b_D$ of the largest power $x_i^D$
present has value less than $m-Dd_i$. Hence \eqref{eq:polynomial}
gives independence modulo $\fa_m(v_i)$. It follows that
\[
 \len(R_i/\fa_m(v_i))\ge
       \sum_{0\le j<m/d_i}\len(R_{i-1}/\fa_{m-jd_i}(v_{i-1})).
\]
The volume limit is unchanged for real indices by comparison with
adjacent integers. After multiplication by $i!/m^i$, the right side
tends to $i V_{i-1}\int_0^{1/d_i}(1-d_i t)^{i-1}\dd t=V_{i-1}/d_i$.
Indeed the terms for which $m-jd_i$ stays bounded contribute zero
to the limit, and for the other terms the relative error in the
volume asymptotic can be made arbitrarily small.
\end{proof}

\subsection{A relation among initial forms}
Suppose that $v_{i-1}$ is monomial in $x_1,\ldots,x_{i-1}$, of
weights $a_j=v(x_j)$. We allow triangular changes of coordinates,
subtracting a polynomial without constant term in earlier variables
from a given variable. Such changes preserve the polynomial rings
of the flag, their origins, and all the numbers $A_j,V_j$.

Write $y=x_i$, $s=v(y)$ and $\delta=d_i-s\ge0$. Give
\[
                S=K[X_1,\ldots,X_{i-1},Y]
\]
the weights $w=(a_1,\ldots,a_{i-1},s)$. Write $w(f)$ for the least
weight of a term in $f$ and $\ini_w f$ for the part of that weight.
Consider the graded homomorphism
\begin{equation}\label{eq:initialmap}
 S\longrightarrow\gr_{v_i} R_i,\qquad
 X_j\longmapsto\ini_{v_i}x_j,\quad Y\longmapsto\ini_{v_i}y .
\end{equation}
Here the component of degree $t$ of the graded ring is the quotient
of the elements of value at least $t$ by those of value greater than
$t$. If \eqref{eq:initialmap} is injective, every polynomial has
value equal to its least weight. Thus $v_i$ is monomial and $d_i=s$.

Otherwise the kernel is generated by a weighted homogeneous
irreducible polynomial $H$ involving $Y$. Indeed, the target is a
domain, and the first $i-1$ initial forms are algebraically
independent. Thus the kernel is a nonzero prime of height one
in the factorial ring $S$. It contains a nonzero homogeneous
element. In a product the least weights add, as do the greatest
weights, so every factor of a homogeneous polynomial is homogeneous.
Write $B=w(H)$. Since $H$ involves $Y$, we have $B\ge s$.

\begin{lemma}\label{lem:order}
For every nonzero polynomial $f$ in $x_1,\ldots,x_{i-1},y$, put
$G=\ini_w f$ and let $t$ be the largest integer such that $H^t$
divides $G$ in $S$. Then
\begin{equation}\label{eq:order}
                        v_i(f)\le w(f)+t\delta .
\end{equation}
In particular $\delta>0$ if \eqref{eq:initialmap} has a nonzero kernel.
\end{lemma}

\begin{proof}
Since $H$ is irreducible and involves $Y$, we have
$H\nmid\partial_YH$ in characteristic zero. The product rule gives
\[
      \partial_Y^t G\equiv
        t!(\partial_YH)^t(G/H^t)\not\equiv0\pmod H .
\]
All surviving terms from weights higher than $w(f)$ still have
weight higher than $w(f)-ts$ after $t$ differentiations. Hence the
initial part of $\partial_y^t f$ has nonzero image in
\eqref{eq:initialmap}, and $v_i(\partial_y^t f)=w(f)-ts$.
Applying \eqref{eq:derivative} $t$ times proves \eqref{eq:order}.
For $f=H(x_1,\ldots,x_{i-1},y)$ the value is strictly greater than
$B$, which proves the last assertion.
\end{proof}

\subsection{The strict volume estimate}
\begin{proposition}\label{prop:gain}
In the preceding notation, if $B>s$, then
\begin{equation}\label{eq:gain}
 \frac{d_i V_i}{V_{i-1}}\ \ge\
 \frac{d_iB}{s(B+\delta)}
       =1+\frac{\delta(B-s)}{s(B+\delta)}>1 .
\end{equation}
\end{proposition}

\begin{proof}
Take homogeneous lifts $b_\alpha$ of a homogeneous $K$-basis of
$S/(H)$. Evaluate the polynomials
\begin{equation}\label{eq:classes}
 H^j b_\alpha,\qquad j\in\N,\qquad
                      w(b_\alpha)+j(B+\delta)<m
\end{equation}
at the chosen parameters. Consider a linear combination $f$ with
coefficients $c_{j\alpha}\in K$, not all zero. Among the terms
with nonzero coefficient take the least weight
$W=w(b_\alpha)+jB$, and let $j_0$ be the least $j$ occurring at
this weight. If $G$ denotes the weight-$W$ part, then
\[
 \frac{G}{H^{j_0}}\equiv
 \sum_{w(b_\alpha)=W-j_0B} c_{j_0\alpha} b_\alpha
 \not\equiv 0\pmod H .
\]
The last assertion follows from linear independence of the residue
classes of the $b_\alpha$. Thus $G=\ini_w f$ and the exact power
of $H$ dividing $G$ is $j_0$. For a term attaining both minima,
\eqref{eq:classes} gives $W+j_0\delta<m$. Lemma~\ref{lem:order}
now gives $v_i(f)\le W+j_0\delta<m$, proving independence modulo
$\fa_m(v_i)$.

To count \eqref{eq:classes}, take the leading monomial $X^\gamma$
of $H$ in any monomial order, writing $X_i=Y$. The monomials not
divisible by $X^\gamma$ represent a homogeneous basis of $S/(H)$.
Group their exponents $\alpha$ by the first index $k$ with
$\alpha_k<\gamma_k$. For a fixed one of the $\gamma_k$ possible
values of $\alpha_k$, the remaining $i-1$ exponents and $j$ range
over the lattice points in a simplex with weights
\[
                 (w_b)_{b\ne k},\quad B+\delta .
\]
The lower bounds $\alpha_b\ge\gamma_b$ for $b<k$ change the cutoff
$m$ by a bounded amount. Dividing the count by $m^i/i!$ and passing
to the limit gives the sum of the simplex volumes in this normalization,
\[
 \sum_{k=1}^i\frac{\gamma_k w_k}{(B+\delta)\prod_{b=1}^i w_b}
  =\frac{B}{(B+\delta)s\prod_{b<i}a_b}.
\]
The lattice point limit follows by Riemann sums and requires no
rationality of the weights. Since $V_{i-1}=1/\prod_{b<i}a_b$,
this proves \eqref{eq:gain}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:flag}]
By Proposition~\ref{prop:basicvol},
\[
 V_n\prod_{i=1}^n d_i=\prod_{i=1}^n\frac{d_iV_i}{V_{i-1}}\ge1.
\]
Each factor on the right is at least one. If the product is one,
then $d_iV_i=V_{i-1}$ at every step of the given flag.

Set $y_1=x_1$, so $v_1(y_1)=d_1$. Suppose we have chosen
$y_1,\ldots,y_{i-1}$ so
that $v_{i-1}$ is monomial in these coordinates with weights
$d_1,\ldots,d_{i-1}$. Start with $y=x_i$ and put $s=v_i(y)$.
Use $y_1,\ldots,y_{i-1},y$ in \eqref{eq:initialmap}. If its kernel
is nonzero, Proposition~\ref{prop:gain} forces the irreducible
homogeneous generator $H$ of the kernel to have weight $B=s$.
Since all the weights are positive, the only monomial of weight
$s$ involving $Y$ is $Y$ itself. After rescaling we thus have
\[
 H=Y-P(X_1,\ldots,X_{i-1}),\qquad w(P)=s,
\]
where $P$ is homogeneous. Replace $y$ by $y-P(y_1,\ldots,y_{i-1})$.
Its value strictly increases because its initial form at weight
$s$ vanishes. This triangular change preserves every field and
local ring in the flag, hence all $A_j,V_j$ and $d_j$. The new
value is at most $d_i$ by Lemma~\ref{lem:derivative}.

At each subtraction the old value $s$ is strictly less than $d_i$
and belongs to the set
\[
 \left\{\sum_{j<i}\alpha_jd_j \ \middle|\
        \alpha_j\in\N,\quad 0<\sum_{j<i}\alpha_jd_j<d_i\right\}.
\]
This set is finite since $\alpha_j<d_i/d_j$ for every $j<i$.
The values increase strictly, so after finitely many steps the
map \eqref{eq:initialmap} is injective. Then $v_i$ is monomial in
$y_1,\ldots,y_{i-1},y$ and $v_i(y)=A_i-A_{i-1}=d_i$. Taking
$y_i=y$ and adding the successive corrections gives the required
$P_i$.

Conversely, the triangular change preserves each $R_i$. In the
stated monomial coordinates, counting monomials of weight less
than $m$ gives $V_i=1/(d_1\cdots d_i)$, hence equality.
The monomial description also holds on the completion. Indeed,
if the least monomial weight of a series is $b$, truncate it
modulo $(y_1,\ldots,y_n)^N$ with $N\min_j d_j>b$. The discarded
terms have value greater than $b$, and the polynomial truncation
has value $b$.
\end{proof}

\begin{example}\label{ex:flag}
Let $v$ be monomial in $u,w$ with weights $1,\tau$, where $\tau>2$.
For the flag given by $x_1=w+u^2$, $x_2=u$, we have
\[
 d_1=2,\qquad d_2=\tau-1,\qquad V_1=1/2,\qquad V_2=1/\tau .
\]
Here $H=X_1-Y^2$, $B=2$, $s=1$ and $\delta=\tau-2$. Thus
\[
 \frac{d_2V_2}{V_1}=\frac{2(\tau-1)}{\tau}
                  =\frac{d_2 B}{s(B+\delta)}>1.
\]
The bound in \eqref{eq:gain} is sharp. The same valuation gives
equality in Theorem~\ref{thm:flag} for the flag given by $u,w$.
\end{example}

\section{The closed point case}\label{sec:closed}

\subsection{Restrictions and complementary sections}
Let $R=K[[x_1,\ldots,x_n]]$ with $K$ uncountable of characteristic
zero. The next lemma applies to arbitrary $\fm$-primary ideals. We will
need the freedom to choose the elements $f_j$ in a smaller ideal.

\begin{lemma}\label{lem:finite}
Let $0<i<n$, $T=K[[x_1,\ldots,x_i]]$ and $r=n-i$. Let $F$ be
$\fm$-primary and let $f_1,\ldots,f_r\in F$ be such that
\[
                  b=\len_R R/(x_1,\ldots,x_i,f_1,\ldots,f_r)
                    <\infty .
\]
Then
\begin{equation}\label{eq:finite}
                      e_R(F)\le b\, e_T(F\cap T).
\end{equation}
\end{lemma}

\begin{proof}
Write $M=R/(f_1,\ldots,f_r)$. Lifts of a $K$-basis of
$M/(x_1,\ldots,x_i)M$ generate $M$ over $T$. Indeed, expand
successively modulo powers of $(x_1,\ldots,x_i)M$. This ideal has finite
colength, so the expansions converge by completeness of $M$.
Thus there is a surjection
$T^b\to M$.

The contraction $F\cap T$ contains a power of the maximal ideal of
$T$. Take an $i$-generated reduction $\fq$ of $F\cap T$, which
exists since $K$ is infinite. The ideal $(\fq,f_1,\ldots,f_r)R$
is a parameter ideal contained in $F$. Both $R$ and $T$ are
Cohen--Macaulay and have the same residue field. Consequently
\[
 \begin{aligned}
 e_R(F)&\le e_R((\fq,f_1,\ldots,f_r)R)=\len_T M/\fq M\\
       &\le b\,\len_T(T/\fq)=b\,e_T(F\cap T).
 \end{aligned}
\]
\end{proof}

Let $v$ be centered at the closed point of $R$, with $A_R(v)<\infty$.
Choose a simultaneous general flag for $I_m=\fa_m(v)$. Write
$T_i=K[[x_1,\ldots,x_i]]$ and use the notation of
Section~\ref{sec:flag} for the restricted valuations. We have
\[
 V_i=\lim_m\frac{e_{T_i}(I_m\cap T_i)}{m^i}
 \quad(i\ge1),\qquad V_n=S_n(v).
\]
These equalities follow from \eqref{eq:cut} and polynomial
approximation. Notice that it is the contraction $I_m\cap T_i$
which occurs in this formula.

\begin{proposition}\label{prop:comparison}
For the chosen flag one has
\begin{equation}\label{eq:comparison}
                      V_n\le V_i S_{n-i}(v)
                      \qquad (0\le i\le n).
\end{equation}
\end{proposition}

\begin{proof}
The two endpoints are equalities. For $0<i<n$, choose $n-i$
elements of $I_m$ giving the length $\sigma_{n-i}(I_m)$ after
cutting by $x_1,\ldots,x_i$. Lemma~\ref{lem:finite} gives
\[
 \frac{e_R(I_m)}{m^n}\le
 \frac{\sigma_{n-i}(I_m)}{m^{n-i}}\,
 \frac{e_{T_i}(I_m\cap T_i)}{m^i}.
\]
Let $m$ tend to infinity.
\end{proof}

\subsection{The equality criterion}
We first record the mixed multiplicities for a monomial valuation,
allowing a positive-dimensional center.

\begin{lemma}\label{lem:weights}
Suppose $v$ is monomial in parameters $y_1,\ldots,y_n$, with
weights $0<a_1\le\cdots\le a_h$ on the first $h$ parameters and
weight zero on the others. Then
\begin{equation}\label{eq:weights}
 S_j(v)=\frac1{a_{h-j+1}\cdots a_h}\quad(1\le j\le h),
 \qquad E_h(v)=\sum_{i=1}^h a_i=A_R(v).
\end{equation}
\end{lemma}
\begin{proof}
On a general section of dimension $j\le h$, the images of
$y_{h-j+1},\ldots,y_h$ form a regular system of parameters, by
independence of their linear parts on the tangent space of the
section. Give them their original weights. The remaining parameters
become series without constant terms. Every term in such a series
has weight at least $a_{h-j+1}$, hence at least the weight of the
parameter it replaces. Thus the image of $\fa_m(v)$ is contained
in the ideal of weight at least $m$ on the section. The reverse
inclusion follows by lifting the monomials in the $j$ chosen
parameters. Counting monomials of weight less than $m$ and using
\eqref{eq:cut} gives the first assertion. The last equality is the
discrepancy formula on a normal crossings model.
\end{proof}

\begin{theorem}\label{thm:closed}
If $v$ is centered at the closed point of $K[[x_1,\ldots,x_n]]$
and $A_R(v)<\infty$, then
\begin{equation}\label{eq:chain}
 E_n(v)\le\sum_{i=1}^n\frac{V_{i-1}}{V_i}\le A_R(v)
\end{equation}
for a simultaneous general flag. In particular $E_n(v)=A_R(v)$
if and only if $v$ is monomial in regular parameters.
\end{theorem}

\begin{proof}
Set $S_j=S_j(v)$ and
\[
                \lambda_i=S_{n-i}/S_{n-i+1},
                \qquad \beta_i=V_{i-1}/V_i .
\]
Log-convexity gives $\lambda_1\le\cdots\le\lambda_n$. By
Proposition~\ref{prop:comparison},
\begin{equation}\label{eq:products}
 \prod_{j=1}^i\beta_j=\frac1{V_i}
   \le\frac{S_{n-i}}{S_n}=\prod_{j=1}^i\lambda_j ,
 \qquad 1\le i\le n,
\end{equation}
with equality for $i=n$. Reordering the $\beta_i$ increasingly can
only decrease each initial product. If $b_1\le\cdots\le b_n$ is the
reordering of $\log\beta_i$ and $c_i=\log\lambda_i$, then
$D_i=\sum_{j\le i}(b_j-c_j)\le0$ and $D_n=0$. By convexity and
summation by parts,
\[
 \sum_i(e^{b_i}-e^{c_i})\ge\sum_i e^{c_i}(b_i-c_i)
             =\sum_{i<n} D_i(e^{c_i}-e^{c_{i+1}})\ge0.
\]
This proves the first inequality of \eqref{eq:chain}. The second
follows from $\beta_i\le d_i$ and $\sum_i d_i=A_R(v)$.

If the outer terms agree, then $\beta_i=d_i$ for each $i$ in
the original order. Thus $V_n\prod_i d_i=1$.
Theorem~\ref{thm:flag} gives monomiality in triangular parameters.
Lemma~\ref{lem:weights} gives the converse.
\end{proof}

\section{Descent from the generic point of the center}\label{sec:descent}

We return to $R=\C[[X_1,\ldots,X_n]]$. Write $I_m=\fa_m(v)$,
$\fp=\operatorname{center}_R(v)$ and $h=\htp\fp$. Throughout this
section $A_R(v)<\infty$. We distinguish the closed point $o$ of
$\Spec R$ from the generic point $\eta$ of $V(\fp)$. Write
$S_j^o=S_j(v)$ and $S_j^\eta=S_j(v_\eta)$, with $v_\eta$ as in
\eqref{eq:completion}.

\subsection{Comparison of the two centers}
\begin{lemma}\label{lem:localize}
For $1\le j\le h$ one has
\begin{equation}\label{eq:localization}
 S_j^o\ge S_j^\eta>0,\qquad
 S_h^o\ge e(R/\fp)\,S_h^\eta .
\end{equation}
\end{lemma}

\begin{proof}
Fix $m$ and $j$. The ideal $I_m$ is $\fp$-primary, since every
element of $\fp$ has a power in $I_m$ and every element outside
$\fp$ has value zero. Choose $j$ elements of $I_m$ generating an
ideal $Q$ and $n-j$ elements of $\fm$ which together realize the
length in \eqref{eq:sections}. Thus $R/Q$ is a complete intersection
of dimension $n-j$, and
\[
       \sigma_j(I_m)\ge e(R/Q)\ge e((R/Q)_{\fp/Q}).
\]
The first inequality compares a parameter ideal with the maximal
ideal. For the second we use Nagata's localization theorem
\cite[(40.1)]{Nagata}. Its hypotheses hold since $R/\fp$ is a
complete domain and
$\dim(R/Q)_{\fp/Q}+\dim R/\fp=(h-j)+(n-h)=n-j$.

In the localized complete intersection choose $h-j$ elements of the
maximal ideal forming a reduction. The resulting length computes
$e((R/Q)_{\fp/Q})$. Since the generators of $Q$ lie in $I_m$,
the minimum property of \eqref{eq:sections} gives
\[
              e((R/Q)_{\fp/Q})\ge \sigma_j(I_m R_{\fp}).
\]
For $j=h$, the prime $\fp$ is minimal over $Q$. The associativity
formula for multiplicities \cite[Theorem~11.2.4]{HS} gives
\[
 e(R/Q)\ge e(R/\fp)\,\len_{R_{\fp}}(R_{\fp}/QR_{\fp})
          \ge e(R/\fp)\,e_{R_{\fp}}(I_m R_{\fp}).
\]
Completion preserves the lengths and multiplicities used here.
Divide by $m^j$ and use \eqref{eq:completion}. Positivity at $\eta$
follows from \eqref{eq:izumi}.
\end{proof}

By the Cohen structure theorem, $R_\eta$ is a formal power series
ring of dimension $h$ over a coefficient field isomorphic to
$\kappa(\fp)$. This field contains a copy of $\C$, so it is
uncountable. By Lemma~\ref{lem:localize} the sequences $S^o$ and
$S^\eta$ are positive through index $h$. They are log-convex by
\eqref{eq:convex}. Applying Lemma~\ref{lem:strict} and then
Theorem~\ref{thm:closed} gives
\begin{equation}\label{eq:globalchain}
 E_l(S^o)\le E_h(S^o)\le E_h(S^\eta)\le A_{R_\eta}(v_\eta)=A_R(v).
\end{equation}
Assume $E_l(v)=A_R(v)$. Since every summand is positive, the
first equality forces $l=h$. Equality in Lemma~\ref{lem:strict}
then gives $S_j^o=S_j^\eta$ for all $j\le h$. In particular,
$S_h^\eta>0$ and the second inequality in \eqref{eq:localization}
force $e(R/\fp)=1$. We have proved
\begin{equation}\label{eq:same}
        S_j^o=S_j^\eta\quad(0\le j\le h),\qquad e(R/\fp)=1 .
\end{equation}
It follows that $R/\fp$ is regular. To see this when $n-h>0$,
choose a parameter reduction of its maximal ideal. The complete
domain $R/\fp$ is finite over the power series ring in these
parameters. Its rank equals the multiplicity of the reduction by
the multiplicity formula for finite modules, since the residue
fields coincide. The rank is therefore one. The power series
ring is integrally closed, so the finite birational extension is
an isomorphism. If $n=h$, we already have $R/\fp=\C$.

Theorem~\ref{thm:closed} gives monomial coordinates for $v_\eta$.
If $h=n$ the proof is complete. Assume $h<n$. We must find
coordinates defined at $o$.

\subsection{Triangular coordinates over the function field}
Choose $n-h$ linear forms $z_1,\ldots,z_{n-h}$ whose images in
$R/\fp$ are regular parameters. We may require that, in addition,
the images $J_m$ of $I_m$ in $R/(z)$ satisfy
\begin{equation}\label{eq:transverse}
                 \sigma_j(J_m)=\sigma_j(I_m)
               \qquad (1\le j\le h,\ m\ge1).
\end{equation}
Indeed, take the first $n-h$ forms of a simultaneous general flag,
imposing also the open transversality condition. For each $m,j$
the remaining cuts of the flag attain the required length in $R/(z)$.
Conversely any such tuple in the quotient lifts to a tuple in $R$
with the same length after adjoining $z$. The minimum property in
\eqref{eq:sections} proves \eqref{eq:transverse}.

Put $B=\C[[z_1,\ldots,z_{n-h}]]$ and $K=\Frac B$. Choose
$x_1,\ldots,x_h\in\fp$ completing the $z_j$ to parameters. We have
\begin{equation}\label{eq:genericring}
 R=B[[x_1,\ldots,x_h]],\qquad
 \fp=(x_1,\ldots,x_h),\qquad R_\eta=K[[x_1,\ldots,x_h]] .
\end{equation}
The second equality follows by reducing modulo $(x)$ and using
$B\simeq R/\fp$. For the third, reduction modulo $(x)^q$ followed
by localization replaces $B$ by $K$ in a free module of truncated
polynomials. Passing to the limit gives the asserted identification.

Apply Theorem~\ref{thm:closed} using this particular coefficient
field $K$. The ordered weights of $v_\eta$ are, by
Lemma~\ref{lem:weights},
\[
             a_i=S_{h-i}^\eta/S_{h-i+1}^\eta,\qquad
                         0<a_1\le\cdots\le a_h .
\]

\begin{lemma}\label{lem:triangular}
After a linear change of the $x_i$ over $\C$, the following
conditions hold simultaneously.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item\label{it:special} For every $m$ and $0<i<h$, the first $i$
variables on $R/(z)$ cut out a section computing $\sigma_{h-i}(J_m)$.
\item\label{it:generic} There are polynomials
$P_i\in K[Y_1,\ldots,Y_{i-1}]$ with $P_1=0$ such that $v_\eta$ is
monomial of weights $a_i$ in
\begin{equation}\label{eq:triangular}
                   y_i=x_i-P_i(y_1,\ldots,y_{i-1}).
\end{equation}
Every monomial $Y^\alpha$ of $P_i$ satisfies
$0<\sum_{j<i}a_j\alpha_j<a_i$.
\end{enumerate}
\end{lemma}

\begin{proof}[First proof]
Fix monomial parameters $u_1,\ldots,u_h$ of $v_\eta$ ordered by
increasing weight. In addition to (i), require that all leading
principal minors of the matrix of linear terms of the $x_i$ in
the $u_j$ be nonzero. Over $K$ these are nonempty open conditions
on the change of basis. Each of the finitely many nonzero
polynomials in the matrix entries defining them has coefficients
in a finite-dimensional $\C$-subspace of $K$. Expand in a basis of
this subspace and require one nonzero component polynomial to be
nonzero. We obtain nonempty open conditions over $\C$, compatible
with the countably many generality conditions in (i). Indeed,
the images of the $x_j$ form a regular system of parameters in
$R/(z)$, so the simultaneous flag construction of
Section~\ref{subsec:families} applies to the $J_m$ in these
coordinates.

Starting with $x_i$, remove terms of weight less than $a_i$ in its
expansion in the $u_j$. We give the induction since the strict
inequality in (ii) will be essential. Work in blocks of equal
weight. Suppose for the completed blocks that the initial forms of
the corrected coordinates generate the polynomial ring in the
corresponding initial forms of the $u_j$. Every term of weight
less than $a_i$ involves only these earlier blocks. Thus the part
of least weight, if below $a_i$, can be canceled by a weighted
homogeneous polynomial of that weight in the earlier $y_j$.
Each subtraction raises the least weight. Only finitely many
monomial weights are below $a_i$. The sum of the subtractions
gives $P_i$ with the stated bounds.

On linear terms each subtraction adds a combination of earlier
rows to the current row. Hence all leading principal minors remain
nonzero. At the end of a block of weight $a$, the leading square
matrix through that block is block upper triangular, since the
corrected variables have no linear terms of lower weight. Its last
diagonal block is therefore invertible. The initial forms of the
new variables are obtained from the $u_j$ of weight $a$ by this
invertible linear transformation and the addition of polynomials
in lower blocks. They generate, together with the previous initial
forms, the polynomial ring through the current block. This also
starts the induction when there are no lower blocks. The full set
of initial forms is algebraically independent. Consequently the
terms of least weight in a nonzero series in the $y_i$ cannot
cancel, proving (ii).
\end{proof}

\begin{proof}[Second proof of Lemma~\ref{lem:triangular}]
Choose the $x_i$ to satisfy (i) and to give a simultaneous general
flag for the ideals $\fa_m(v_\eta)$ over $K$. This requires only
countably many open conditions over $K$ and $\C$. For each
nonvanishing condition over $K$, expand the coefficients in a
$\C$-basis of their span and require one nonzero component
polynomial to be nonvanishing. Since $\C$ is uncountable, a
single change of basis over $\C$ meets all these conditions.

For this flag put $\beta_i=V_{i-1}/V_i$ as in the proof of
Theorem~\ref{thm:closed}. In \eqref{eq:products} we have
$\lambda_i=a_i$, so
$\Delta_i=\sum_{j\le i}\log(\beta_j/a_j)\le0$ and $\Delta_h=0$.
Since $E_h(S^\eta)=A_{R_\eta}(v_\eta)$, equality holds throughout
\eqref{eq:chain}. Hence $\beta_i=d_i$ for every $i$. Summation by
parts and $a_1\le\cdots\le a_h$ give
\[
 0=\sum_{i=1}^h(\beta_i-a_i)
 \ge\sum_{i=1}^h a_i\log(\beta_i/a_i)
 =\sum_{i<h}(a_i-a_{i+1})\Delta_i\ge0 .
\]
As $\log t<t-1$ for $t>0$, $t\ne1$, this forces
$\beta_i=a_i$ in the given order. Now $V_h\prod_i d_i=1$
and $d_i=a_i$. Theorem~\ref{thm:flag} gives (ii).
\end{proof}

\subsection{Specializing the valuation ideals}\label{subsec:specialize}
We prove that the coefficients of the $P_i$ in \eqref{eq:triangular}
belong to $B$. Fix a valuation ring $W$ of $K$ dominating $B$ at
its closed point. Write $\mathfrak n$ for its maximal ideal,
$k'$ for its residue field and $\nu$ for its valuation. We allow
$\nu$ to have arbitrary rank. Recall that $v_\eta$ is trivial on
$K^*$.

Put $D=k'[[x_1,\ldots,x_h]]$ and $D_i=k'[[x_1,\ldots,x_i]]$.
Write $\rho:W[[x_1,\ldots,x_h]]\to D$ for coefficientwise
reduction, which is surjective. Set
\begin{equation}\label{eq:specialization}
 F_m=\rho\bigl(W[[x_1,\ldots,x_h]]\cap\fa_m(v_\eta)\bigr).
\end{equation}
These are ideals with $F_mF_b\subseteq F_{m+b}$. On $B$ the
reduction map factors through $B/(z)=\C\subseteq k'$. Thus the
image of $I_m$ in $D$ is obtained by first passing to $J_m$ on
the section $z=0$. Since $I_m\subseteq\fa_m(v_\eta)$, we have
\begin{equation}\label{eq:contain}
                              J_mD\subseteq F_m.
\end{equation}

Contraction need not commute with specialization. For example,
take $B=W=\C[[z]]$, $K=\C((z))$ and the valuation monomial in
$x,y-z^{-1}x$ with weights $1,2$. Its second valuation ideal
$(y-z^{-1}x,x^2)$ contracts to $(x^2)$ in $K[[x]]$, which
specializes to $(x^2)$ in $\C[[x]]$. On the other hand,
$zy-x$ reduces to $-x$. In fact $J_2=F_2=(x,y^2)$, since the
generic ideal contains $(x,y)^2$ and its linear terms over $W$
are multiples of $zy-x$ over $W$. Thus $F_2\cap\C[[x]]=(x)$.
This choice of $x$ fails Lemma~\ref{lem:triangular}(i). The
ideal $J_2$ has order one, but its image modulo $x$ has order
two. For the flag chosen in that lemma we estimate $F_m\cap D_i$
directly using \eqref{eq:contain}.

\begin{lemma}\label{lem:specialization}
For every $m$,
\begin{equation}\label{eq:length}
          \len_D(D/F_m)=\len_{R_\eta}(R_\eta/\fa_m(v_\eta)).
\end{equation}
Moreover, for $1\le i<h$ one has
\begin{equation}\label{eq:prefix}
 U_i:=\lim_m\frac{i!\,\len_{D_i}(D_i/(F_m\cap D_i))}{m^i}
                    \ge\frac1{a_1\cdots a_i}.
\end{equation}
\end{lemma}

\begin{proof}
Fix $m$ and put $q=\lceil m/a_1\rceil$. Each $x_j$ belongs to
the maximal ideal of $R_\eta$ and has value at least $a_1$.
Thus $(x)^q R_\eta\subseteq\fa_m(v_\eta)\subseteq(x)R_\eta$.
By lifting coefficients of terms of degree at least $q$ and
then contracting to the subrings $D_i$, we obtain
\[
 \begin{aligned}
 (x)^qD &\subseteq F_m\subseteq (x)D,\\
 (x_1,\ldots,x_i)^qD_i &\subseteq F_m\cap D_i
                    \subseteq (x_1,\ldots,x_i)D_i .
 \end{aligned}
\]
In particular, all these ideals are proper and of finite colength.

We compute the reduction in \eqref{eq:specialization} modulo
$(x)^q$. Identify $R_\eta/(x)^q$ with $K^N$ using the monomials
of total degree less than $q$, and let $L\subseteq K^N$ be the
image of $\fa_m(v_\eta)$. Then $F_m/(x)^qD$ is the image of
$L\cap W^N$ in $(k')^N$. Indeed, the polynomial representative
of any vector in $L\cap W^N$ belongs to the generic ideal, since
the discarded terms already lie in $(x)^qR_\eta$.

If $L$ has dimension $b>0$, form a matrix whose rows are a basis.
Choose a nonzero $b\times b$ minor of least $\nu$-value.
This uses only a finite comparison in the ordered value group of
$\nu$. Multiply on the left by the inverse of the corresponding
square submatrix. The chosen columns now form the identity, and
Cramer's rule puts every entry in $W$. The pivot columns recover
the coefficients of any linear combination of the rows. Thus the
new rows form a $W$-basis of $L\cap W^N$ and remain independent
after reduction. Both quotient lengths in \eqref{eq:length} are
therefore $N-b$, also when $b=0$.

The families $(F_m)_m$ and $(F_m\cap D_i)_m$ are graded. By
\eqref{eq:cut} and \eqref{eq:length},
$\lim_m e_D(F_m)/m^h=S_h^\eta$, and the limits $U_i$ exist and
equal $\lim_m e_{D_i}(F_m\cap D_i)/m^i$.
To bound them, choose $h-i$ elements of $J_m$ as in
Lemma~\ref{lem:triangular}(i), giving length $\sigma_{h-i}(J_m)$
after cutting by $x_1,\ldots,x_i$. The quotient is killed by a
power of the maximal ideal, so its length is unchanged by extending
the coefficient field from $\C$ to $k'$. These same elements
belong to $F_m$ by \eqref{eq:contain}. Since $k'$ contains $\C$,
Lemma~\ref{lem:finite} applies over $k'$ and gives
\[
 \frac{e_D(F_m)}{m^h}\le
 \frac{\sigma_{h-i}(J_m)}{m^{h-i}}\,
 \frac{e_{D_i}(F_m\cap D_i)}{m^i}.
\]
By \eqref{eq:transverse}, the first factor on the right tends to
$S_{h-i}^o>0$. Passing to the limit and using \eqref{eq:same} gives
\[
 U_i\ge\frac{S_h^\eta}{S_{h-i}^o}
     =\frac{S_h^\eta}{S_{h-i}^\eta}=\frac1{a_1\cdots a_i}.
 \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:valuations}]
The inequality follows from \eqref{eq:globalchain}. Suppose
equality holds. We have $l=h$ and \eqref{eq:same}. The case
$h=n$ follows from Theorem~\ref{thm:closed}, so let $h<n$ and
choose coordinates as in Lemma~\ref{lem:triangular}.

Fix $W$ as in Section~\ref{subsec:specialize}. Suppose $i$ is
the first index for which $P_i$ has a coefficient outside $W$.
Since $P_1=0$, we have $i\ge2$. Put $r=i-1$. The triangular
change in the first $r$ variables and its inverse are defined
over $W$. Hence $\bar y_1,\ldots,\bar y_r$ are coordinates on
$D_r$. Let $\mu$ be the monomial valuation with weights
$a_1,\ldots,a_r$ in these coordinates and put $L_m=F_m\cap D_r$.
Then
\[
                        \fa_m(\mu)\subseteq L_m .
\]
Indeed, each monomial generator $\bar y^\alpha$ of $\fa_m(\mu)$
lifts to $y^\alpha$ with $v_\eta(y^\alpha)=\mu(\bar y^\alpha)$.

Choose a nonzero coefficient $c$ of $P_i$ of least $\nu$-value.
Then $\nu(c)<0$, so $c^{-1}\in\mathfrak n$. Every coefficient
of $c^{-1}P_i$ belongs to $W$ and at least one is a unit. Thus
$c^{-1}y_i$ belongs to $W[[x_1,\ldots,x_h]]$ and reduces to
\[
 g=-\overline{c^{-1}P_i}(\bar y_1,\ldots,\bar y_r)\in D_r .
\]
The term $c^{-1}x_i$ has disappeared. Since the $\bar y_j$ are
coordinates, $g\ne0$, and the strict weight bounds in
Lemma~\ref{lem:triangular}(ii) give $0<\gamma:=\mu(g)<a_i$.

Set $s=\lceil m/a_i\rceil$. As $v_\eta$ is trivial on $K^*$,
$v_\eta((c^{-1}y_i)^s)=sa_i\ge m$. Consequently $g^s\in L_m$.
For $m$ sufficiently large we have $m-s\gamma>0$. The equality
$\mu(fg^s)=\mu(f)+s\gamma$ gives
\[
               (\fa_m(\mu):g^s)=\fa_{m-s\gamma}(\mu).
\]
This is the kernel of the map $D_r\to L_m/\fa_m(\mu)$ sending
$f$ to the class of $fg^s$. Taking lengths therefore gives
\[
 \len_{D_r}(D_r/L_m)
 \le \len_{D_r}(D_r/\fa_m(\mu))
       -\len_{D_r}(D_r/\fa_{m-s\gamma}(\mu)).
\]
Since $(m-s\gamma)/m\to1-\gamma/a_i>0$, the second term contributes
to the leading coefficient. Multiplying by $r!/m^r$ and using
the monomial volume formula for $\mu$ yields
\[
 U_r\le\frac{1-(1-\gamma/a_i)^r}{a_1\cdots a_r}
       <\frac1{a_1\cdots a_r},
\]
contrary to \eqref{eq:prefix}.

It follows that all coefficients of all the $P_i$ belong to
every such $W$. Their intersection is $B$. Indeed, if $b\in K$
lies outside the normal Noetherian domain $B$, then
$\ord_{\mathfrak q}(b)<0$ for some height-one prime $\mathfrak q$
of $B$. The residue field of $B_{\mathfrak q}$ is
$\Frac(B/\mathfrak q)$. Choose a valuation ring of this field
dominating $B/\mathfrak q$ at the closed point. Its inverse image
under the residue map of $B_{\mathfrak q}$ is a valuation ring of
$K$ dominating $B$ at the closed point. It excludes $b$, as it
is contained in $B_{\mathfrak q}$.

Thus \eqref{eq:triangular} defines a triangular change over $B$.
Writing a series in $R=B[[y_1,\ldots,y_h]]$ and evaluating it in
$K[[y_1,\ldots,y_h]]$ shows that its value is the least weight
of a monomial having nonzero coefficient in $B$. This is
\eqref{eq:monomial} with the $z_j$ of weight zero.
Lemma~\ref{lem:weights} gives the converse and the weight formula.
\end{proof}

\begin{example}\label{ex:pole}
The following example illustrates the role of \eqref{eq:same}.
Let $R=\C[[z,w,x,y]]$ and $K=\Frac\C[[z,w]]$. Restrict to $R$
the monomial valuation on $K[[x,y]]$ with weights $1,2$ in
$x,y-(w/z)x$. Its center is $(x,y)$ and
$(S_1^\eta,S_2^\eta)=(1/2,1/2)$.

Put $H=zy-wx$. If $f\in I_m$, its homogeneous part of degree
$d<m$ in $x,y$ is divisible by $H^{m-d}$ over $K$. Indeed in
$x,y-(w/z)x$ a term of degree $d$ has weight $d$ plus the exponent
of the second variable. As $H$ is primitive over the factorial
ring $\C[[z,w]]$, the divisibility holds over this ring as well.
The part of degree $d$ thus has ordinary order at least $m$ in
$R$. It follows that
\[
                     (x,y)^m\subseteq I_m\subseteq\fm^m .
\]
On a general surface section the two outside ideals have the same
image. Hence $(S_1^o,S_2^o)=(1,1)$, and $E_2(v)=2<3=A_R(v)$.
\end{example}

\begin{remark}\label{rem:infinite}
We have used equality only for finite quantities. In fact, if
$1/0$ is interpreted as $+\infty$, allowing equality of two
infinities gives counterexamples already for $l=1$. Consider
the substitution into the field of generalized series with
rational exponents
\[
                    x=t,\qquad y=\sum_{i\ge1}t^{i!+2^{-i}} .
\]
It defines an injection of $\C[[x,y]]$. Indeed both orders are
positive, and a nonzero element in the kernel, after removing a
power of $x$, would give by Weierstrass preparation an algebraic
relation for $y$ over $\C((t))$. This contradicts the Newton--Puiseux
theorem since the denominators of its exponents are unbounded.

Let $v$ be the induced order. For the truncation $y_N$ to $N$ terms,
take the product of $Y-\sigma(y_N)$ over all $2^N$ automorphisms
of $\C((t^{1/2^N}))/\C((t))$. The product is a monic polynomial
$G_N(x,Y)$ with coefficients in $\C[[x]]$. Its ordinary order
is $2^N$ since every root has order greater than one. The identity
factor gives $v(G_N(x,y))\ge (N+1)!$. Thus $A_R(v)=+\infty$
by \eqref{eq:izumi}, and testing powers of $G_N$ gives
$S_1(v)\le 2^N/(N+1)!$ for all $N$. Hence $S_1(v)=0$. No
monomial valuation centered at the closed point has unbounded
ratio to ordinary order.
\end{remark}

\section{Equality for ideals}\label{sec:ideals}

\subsection{The intercepts of the Newton polyhedron}
We now pass from valuations to ideals. The following observation
isolates the integrality issue in this passage.

\begin{lemma}\label{lem:intercepts}
Suppose $v$ is monomial in $y_1,\ldots,y_n$ with positive weights
$a_1,\ldots,a_l$ on the first $l$ parameters and weight zero on
the others. Put $D=\fa_1(v)$. Then
\[
                  \sigma_l(D)\ge\frac1{a_1\cdots a_l}
\]
with equality if and only if $b_i=1/a_i$ is an integer for every
$i\le l$. In that case $D=\cl{(y_1^{b_1},\ldots,y_l^{b_l})}$.
\end{lemma}

\begin{proof}
The ideal $D$ is generated by the monomials $y^\alpha$ in the
first $l$ parameters for which $\alpha$ belongs to
\[
 P=\{u\in\R_{\ge0}^l\mid a_1u_1+\cdots+a_lu_l\ge1\}.
\]
On a general $l$-dimensional section these parameters give coordinates.
The Newton polyhedron $Q$ of the image ideal is the convex hull of
$P\cap\N^l$. It is closed, since it is the sum of the convex hull
of finitely many minimal exponents and the positive orthant.

Recall that the multiplicity of a monomial ideal of finite colength
with polyhedron $Q$ is $l!$ times the volume of $\R_{\ge0}^l\setminus Q$.
Indeed, if there are $r$ monomial generators, the exponents of its
$m$-th power lie in $mQ$ and contain every lattice point of
$(m+r)Q$. For the latter inclusion write such a point as a
nonnegative combination of the generator exponents with coefficients
summing to $m+r$, plus a vector in the orthant. Rounding the
coefficients down leaves sum at least $m$. The two lattice counts
for the complements have the same leading term.

Since $Q\subseteq P$, the complementary volume is at least that of
the simplex with intercepts $1/a_i$. If $1/a_i$ is not integral,
then $Q$ meets the $i$-th axis first at
$\lceil1/a_i\rceil$ on that axis. A neighborhood of the corresponding
vertex of $P$ is disjoint from $Q$, and its intersection with $P$
has positive $l$-dimensional volume. This proves strictness.
Suppose now that each $b_i=1/a_i$ is an integer. Then $P=Q$
since all vertices of $P$ are lattice points. Put
$J=(y_1^{b_1},\ldots,y_l^{b_l})$ and take a common multiple $N$
of the $b_i$. For each monomial generator $y^\alpha$ of $D$,
\[
 (y^\alpha)^N=\prod_{i=1}^l(y_i^{b_i})^{N\alpha_i/b_i},
 \qquad \sum_{i=1}^l N\alpha_i/b_i\ge N .
\]
All the exponents on the right are integers. Hence
$(y^\alpha)^N\in J^N$, which proves $D\subseteq\cl J$.
Conversely, if $f$ is integral over $J$, write
$f^t+c_1f^{t-1}+\cdots+c_t=0$ with $c_j\in J^j$. Since
$v(J)=1$, we have $v(c_j)\ge j$. If $v(f)<1$, the term $f^t$
would be the unique term of least value, a contradiction.
Thus $f\in D$, proving $\cl J=D$ even in the presence of
weight-zero parameters.
\end{proof}

\begin{remark}
In the reduction of \cite[Proposition~6.7]{Baily} it is useful to
keep track of the top mixed multiplicity. Strict inclusion of Newton
polyhedra alone need not change the threshold. For instance, with
weights $2/3,1/3$ one has $D=(x^2,xy,y^3)$. Its Newton polyhedron
omits $(3/2,0)$ from the half-space $2u_1+u_2\ge3$ in the orthant.
Both polyhedra meet the diagonal first at $(1,1)$, so the threshold
of $D$ is still $1$ by the monomial formula \cite{Howald}. Its
multiplicity, however, is $5>9/2$.
\end{remark}

\subsection{Proof of the classification}
\begin{proof}[Proof of Theorem~\ref{thm:ideals}]
Suppose $\lct(I)=E_l(I)$. The scheme $X=\Spec R$ is regular
and excellent of characteristic zero. Apply
\cite[Lemma~1.7, formula~(1.4)]{JM} with $\fq=\mathcal O_X$.
A prime divisor $E$ on a log resolution of $I$ computes the
threshold, so $\lct(I)=A_R(\ord_E)/\ord_E(I)$. Put
$v=\ord_E/\ord_E(I)$.
Then $v(I)=1$, $A_R(v)=\lct(I)$, and the center $\fp$ contains
$I$, so $h=\htp\fp\ge\htp I\ge l$. For every $m$ we have
$I^m\subseteq\fa_m(v)$. Consequently
\begin{equation}\label{eq:squeeze}
           \sigma_j(I)\ge S_j(v)\qquad(1\le j\le l).
\end{equation}
By Lemma~\ref{lem:strict} and Theorem~\ref{thm:valuations},
\[
        \lct(I)=E_l(I)\le E_l(v)\le A_R(v)=\lct(I).
\]
Thus equality holds in \eqref{eq:squeeze} for every $j\le l$.
Moreover $h=l=\htp I$ and $v$ is monomial in parameters
$y_1,\ldots,y_n$. Order its positive weights as
$a_1\ge\cdots\ge a_l>0$ and let the others be zero.

Put $D=\fa_1(v)$. The inclusions $I\subseteq D$ and
$D^m\subseteq\fa_m(v)$ give
\[
 \frac1{a_1\cdots a_l}=\sigma_l(I)\ge\sigma_l(D)
                   \ge S_l(v)=\frac1{a_1\cdots a_l}.
\]
By Lemma~\ref{lem:intercepts}, the numbers $b_i=1/a_i$ are integers
and $D=\cl{(y_1^{b_1},\ldots,y_l^{b_l})}$. The formula for the
$b_i$ follows from \eqref{eq:weights} with the order reversed.

It remains to prove $\cl I=D$. We give a direct proof of the
special case of \cite[Lemma~6.6]{Baily} needed here. Choose $n-l$ general
linear forms $z$ completing $y_1,\ldots,y_l$ to a regular system of
parameters and computing $\sigma_l$ for both $I$ and $D$. Denote
images in $R/(z)$ by primes. Then $I'\subseteq D'$ have finite
colength and equal multiplicity. The section ring is complete
and regular, hence formally equidimensional. Rees's multiplicity
theorem \cite{Rees} (see also \cite[Theorem~11.3.1]{HS}) implies
that $I'$ is a reduction of $D'$, say
$(D')^{q+1}=I'(D')^q$ for some $q\ge0$.

To lift this equation, write series in $y_1,\ldots,y_l$ with
coefficients in $\C[[z]]$. For each $t$, the ideal $D^t$ is
generated by monomials in the $y_i$ alone. Thus $R/D^t$ is free
over $\C[[z]]$, with basis the finitely many monomials outside
$D^t$. In particular $D^t\cap(z)=(z)D^t$. As $ID^q\subseteq
D^{q+1}$, lifting the equation gives
\[
 D^{q+1}=ID^q+\bigl(D^{q+1}\cap(z)\bigr)
         =ID^q+(z)D^{q+1}.
\]
Nakayama's lemma applied to $D^{q+1}/ID^q$ yields $D^{q+1}=ID^q$.
Thus $D$ is integral over $I$ and $\cl I=D$.

Conversely suppose \eqref{eq:diagonal} holds. The threshold and
all mixed multiplicities are invariant under integral closure.
On a general $j$-dimensional section, $1\le j\le l$, the images
of $y_1,\ldots,y_j$ are parameters. The other generators
$y_k^{b_k}$, $j<k\le l$, have order at least $b_j$ there. Every
monomial of degree at least $b_j$ in these $j$ parameters satisfies
$\sum_{i\le j}\alpha_i/b_i\ge1$ and hence belongs to the integral
closure of the first $j$ pure powers. It follows that
$\sigma_j(I)=b_1\cdots b_j$. The monomial threshold formula
\cite{Howald} gives $\lct(I)=\sum_{i=1}^l 1/b_i=E_l(I)$.
The formula applies to the formal ring by completion in the
coordinates $y_i$, cf.\ \cite[Proposition~1.9]{JM}.
\end{proof}

\goodbreak
\begin{samepage}
\begin{corollary}[Bivi\`a-Ausina's conjecture]\label{cor:analytic}
Let $I$ be an ideal of finite positive colength in
$\C\{X_1,\ldots,X_n\}$. Then $\lct(I)=E_n(I)$ if and only if
there are polynomials $p_1,\ldots,p_n$ vanishing at the origin
with invertible linear part and positive integers $b_1,\ldots,b_n$
such that
\[
                   \cl I=\cl{(p_1^{b_1},\ldots,p_n^{b_n})}.
\]
\end{corollary}

\begin{proof}
The mixed multiplicities agree with those of the completion
by the length formula \eqref{eq:sections}, since completion
preserves finite lengths and the spaces of choices of general
elements modulo the maximal ideal. For the threshold, choose
$N$ with $\fm^N\subseteq I$,
truncate generators modulo $\fm^N$ and adjoin the monomials of
degree $N$. This gives polynomial generators. A log resolution of
this polynomial ideal computes the analytic threshold at the
origin. The completion map from the local polynomial ring at the
origin is regular and faithfully flat. Thus the threshold in the
completion is the same by \cite[Proposition~1.9]{JM}.

Apply Theorem~\ref{thm:ideals} in the completion. Choose
$M\ge\max\{2,1+\sum_i(b_i-1)\}$ and let $p_i$ be the truncation
of $y_i$ modulo $\fm^M$. The $p_i$ still have invertible linear
part. Both parameter-power ideals contain $\fm^M$, by counting
degrees in their respective parameters, and they agree modulo
$\fm^M$. They are therefore equal in the completion.

Equality of integral closures descends in this situation. If
$J=(p_1^{b_1},\ldots,p_n^{b_n})$, both completed ideals are
reductions of the completion of $I+J$. The two reduction equations
descend by faithful flatness. This proves the assertion in the
analytic ring. The reverse implication follows by completion and
Theorem~\ref{thm:ideals}. The inverse function theorem makes the
polynomial tuple a local biholomorphism.
\end{proof}
\end{samepage}

\section*{AI Declaration}

The authors have made substantial use of OpenAI Codex (model \mbox{gpt-6.3-astra})  in this project. The main results
emerged from discussion with AI, during which we supplied the main ideas
and directed the research. We used AI to assess the feasibility of proposed approaches, develop
technical arguments, check proofs and references, and improve the exposition.
We have independently checked the arguments and references, and have substantially revised
the manuscript.

\clearpage
\pagestyle{references}

\end{document}